\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[a4paper,textwidth=151mm,textheight=234mm,centering,headsep=7mm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Zhuoheng Wu},
 pdftitle={Regular sequences of three power sums},
 pdfkeywords={power sums, regular sequences, common zeros, 3-adic valuations},
 pdfsubject={The Conca--Krattenthaler--Watanabe conjecture in three variables}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\kk}{\kappa}
\newcommand{\pp}{\mathfrak m}
\newcommand{\vthree}{\nu_3}
\newcommand{\inord}{\operatorname{ord}_t}
\newcommand{\res}[1]{\overline{#1}}
\newcommand{\tm}[1]{[#1]}
\newcommand{\pair}[1]{P_{#1}}
\newcommand{\eqn}[1]{\eqref{#1}}
\newcommand{\casehead}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\title{Regular sequences of three power sums}
\author{Zhuoheng Wu}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan, China}
\email{2024302011099@whu.edu.cn}
\date{December 17, 2026}

\begin{document}
\begin{abstract}
Let \(p_n=X^n+Y^n+Z^n\). We prove the conjecture of Conca,
Krattenthaler and Watanabe that for positive integers \(a<b<c\)
with \(\gcd(a,b,c)=1\), the sequence \(p_a,p_b,p_c\) is regular
in \(\C[X,Y,Z]\) if and only if \(6\mid abc\).
The main step is local. For fixed units \(x,y\in\overline{\Q}_3\),
any three distinct positive integers \(n\) satisfying \(1+x^n+y^n=0\)
have the same \(3\)-adic valuation. We give sharp bounds for approximate
zeros. If the degree valuations are pairwise distinct and the two
largest differ by \(r\), at least one sum has valuation at most
\(1+3^{-r-1}\). We determine the optimum for each such triple by
a finite calculation over the residue field. We also restrict the
possible common projective zeros when \(6\nmid abc\).
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For \(n\ge1\), let \(p_n=X^n+Y^n+Z^n\).
We prove the following conjecture of Conca, Krattenthaler and
Watanabe~\cite[Conjecture~2.10]{CKW}.

\begin{theorem}\label{thm:ckw}
Let \(0<a<b<c\) be integers with \(\gcd(a,b,c)=1\).
Then \(p_a,p_b,p_c\) form a regular sequence in \(\C[X,Y,Z]\)
if and only if \(6\mid abc\).
\end{theorem}

Conca, Krattenthaler and Watanabe~\cite{CKW} proved necessity
and established sufficiency for several families of triples.
Mel\'anov\'a, Sturmfels and Winter~\cite[Conjecture~12]{MSW}
conjectured a description of all common projective zeros, including
the case \(6\nmid abc\). Conca, Singh and Soundararajan~\cite[Theorems~4.1 and~5.1]{CSS}
proved this description for \(a=1\) and showed that for each fixed
\(a\) there are only finitely many possible counterexamples to
Theorem~\ref{thm:ckw}. Abedelfatah~\cite{Ab} treated the triples
\((r,r+1,3r+j)\) for \(j=1,2\).

The two prime factors of \(6\) play different roles. Under the gcd hypothesis, an even
degree forces all three coordinates of a suitably normalized common
zero to be \(3\)-adic units. Divisibility of \(abc\) by \(3\)
then conflicts with the next theorem, since the degrees have gcd \(1\).

Let \(v\) be the valuation on \(\overline{\Q}_3\) normalized by
\(v(3)=1\), with \(v(0)=\infty\). Write \(\vthree\) for its
restriction to \(\Q_3\). For \(n\ge1\) put \(S_n(x,y)=1+x^n+y^n\).

\begin{theorem}\label{thm:local}
Let \(x,y\in\overline{\Q}_3\) satisfy \(v(x)=v(y)=0\).
If \(S_a(x,y)=S_b(x,y)=S_c(x,y)=0\) for distinct positive
integers \(a,b,c\), then \(\vthree(a)=\vthree(b)=\vthree(c)\).
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:ckw} assuming Theorem~\ref{thm:local}]
The sequence is regular if and only if the three forms have no
common projective zero. We include an elementary proof of this
criterion in Appendix~\ref{app:facts}.

If \(2\nmid abc\), all three forms vanish at \([1:-1:0]\).
If \(3\nmid abc\), they vanish at \([1:\omega:\omega^2]\),
where \(\omega\) is a primitive cube root of unity.

Conversely, suppose \(6\mid abc\) and let \(P\) be a common
projective zero. We first check that its coordinate ratios are
algebraic. On the chart \(Z=1\), eliminating \(Y\) from the first
two equations gives
\begin{equation}\label{eq:elim}
 (1+X^a)^b-(-1)^{a+b}(1+X^b)^a=0.
\end{equation}
Since \(a<b\), the coefficient of \(X^a\) is \(b\ne0\).
Thus \(X\) is algebraic, and the same holds for \(Y\).
Symmetry covers the other charts. In particular the first two
forms alone have only finitely many common projective zeros.

The coordinates in any such chart therefore generate a number field.
Embed this field in \(\overline{\Q}_3\) by choosing roots of
successive minimal polynomials. Divide by a coordinate of least
valuation and permute the coordinates to write \(P=[x:y:1]\)
with \(v(x),v(y)\ge0\).
If \(x\) reduces to zero, the residue \(z\) of \(y\) satisfies
\(z^a=z^b=z^c=-1\). Thus the order of \(z^2\) divides
\(\gcd(a,b,c)=1\). An even exponent would then give
\(1=-1\) in characteristic \(3\). Interchanging \(x\) and \(y\)
excludes the other possibility.
Both coordinates are units. By Theorem~\ref{thm:local} the three
degrees have the same \(3\)-adic valuation. Their gcd is \(1\),
so this valuation is zero, contrary to \(3\mid abc\).
\end{proof}

\subsection*{The local argument}
Suppose that three sums vanish and that the degree valuations
are not all equal. Divide the degrees by their largest common power
of \(3\) and raise the coordinates to that power. We now have
\(S_m=S_{Qd}=0\), where \(3\nmid md\) and \(Q=3^k>1\).
Frobenius gives \(S_{Qd}\equiv S_d^Q\pmod 3\).
The difference has valuation exactly \(1\) by \eqn{eq:mod9},
so \(v(S_d)=1/Q\).

Section~\ref{sec:ram} parametrizes the curve \(S_m=0\) near the
residue point. If the reduction of \(S_d\) has order \(h\) in
the parameter \(T\), then \(v(T)=1/(Qh)\). There is more information
in the next digit. The same calculation determines \(T^{Qh}/3\)
modulo \(3\) as a truncated power series in \(T\).
Terms of degree less than \(Qh\) can be read off separately
because their valuations are distinct and less than \(1\).

The third degree leads to three cases.
\begin{itemize}
\item If the two multiples of \(3\) have different valuations,
their series for \(T^{Qh}/3\) disagree in a specific coefficient.
\item If the two multiples have the same valuation, raising the
coordinates to the power \(Q\) gives two degrees prime to \(3\).
The cancellation criterion of Section~\ref{sec:two} then restricts
\(h\). Section~\ref{sec:two-mult} treats both cases.
\item If only one degree is divisible by \(3\), the same criterion
forces \(h=2\). Section~\ref{sec:one-mult} rules this out by
comparing coefficients through degree two.
\end{itemize}

\subsection*{Further results}
When the degree valuations are not all equal, how large can the
minimum of the three valuations \(v(S_n)\) be?
Theorem~\ref{thm:sharp} gives a sharp bound in terms of the spacing
of degrees with equal valuation. If all three valuations are distinct
and the two largest differ by \(r\), Theorem~\ref{thm:profile}
gives the sharper bound \(1+3^{-r-1}\) and a finite test for the
optimal value for each triple. Finally, Section~\ref{sec:odd}
uses Theorem~\ref{thm:local} to study the common zeros predicted
by Mel\'anov\'a, Sturmfels and Winter, both for odd degrees and
for degrees prime to \(3\).

\section{A local parameter and its leading terms}\label{sec:ram}
On the curve \(S_m=0\), with \(3\nmid m\), a second equation of
degree \(Qd\) divisible by \(3\) determines both the valuation of
a parameter and a unit modulo \(3\). We keep the error term in
Proposition~\ref{prop:Z} for use with approximate zeros.

Work in a finite extension \(K/\Q_3\) containing \(x,y\).
Let \(\OO\) be its valuation ring, \(\pp\) its maximal ideal
and \(\kk=\OO/\pp\) its residue field. A bar denotes reduction
modulo \(\pp\). We also reduce modulo \(3\OO\). An element of
valuation strictly between \(0\) and \(1\) vanishes in \(\kk\)
but survives in \(\OO/3\OO\). This distinction will let us
compare coefficients in \eqn{eq:inject}.

We use the complete subring \(\mathcal R\subseteq\OO\) with
residue field \(\kk\) and maximal ideal \(3\mathcal R\).
In particular, \(\kk=\mathcal R/3\mathcal R\) embeds in
\(\OO/3\OO\). For \(A\in\kk^\times\) we write \(\tm A\)
for its Teichm\"uller lift, the unique lift of order prime to \(3\).
For \(z\in\pp\) and \(r\in\Z_3\), we define \((1+z)^r\)
by the binomial series. Appendix~\ref{app:facts} recalls these
constructions.

\subsection*{A parameter on the curve}
Fix units \(x,y\) with \(S_m(x,y)=0\) and \(3\nmid m\).
Write \(S_j=S_j(x,y)\) and set
\[
 \pair j=(A_j,B_j)=(\res x^{\,j},\res y^{\,j}),\qquad
 (A,B)=\pair m,\qquad D=AB,\qquad A+B=-1.
\]
The Teichm\"uller lifts of \(A,B\) do not sum to \(-1\).
Write \(P\) for the error and \(T,T_y\) for the deviations
of \(x^m,y^m\) from their lifts. Thus
\begin{equation}\label{eq:T}
 \alpha=\tm A,\quad \beta=\tm B,\quad P=1+\alpha+\beta,\quad
 T=x^m-\alpha,\qquad T_y=y^m-\beta=-P-T .
\end{equation}
To see that \(v(P)=1\), we use the following identity. For
\(F=1+U+V\) and \(E=U+V+UV\) we have
\begin{equation}\label{eq:cube}
 1+U^3+V^3=F^3+3(UV-FE).
\end{equation}
Take \(U,V\) to be the Teichm\"uller lifts of the cube roots of
\(A,B\) in \(\kk\). Then \(\res F^3=1+A+B=0\), so
\(F\in3\mathcal R\). The left side of \eqn{eq:cube} is \(P\).
On the right, \(UV-FE\) is a unit and \(F^3\in27\mathcal R\).
Hence \(v(P)=1\).

For \(3\nmid j\) put \(r=j/m\).
The principal unit \(x^j/\tm{A_j}\) has \(m\)-th power
\((x^m/\alpha)^j=(1+T/\alpha)^j\).
Uniqueness of the principal \(m\)-th root, applied also to \(y\), gives
\begin{equation}\label{eq:series}
 x^j=\tm{A_j}(1+T/\alpha)^r,\qquad
 y^j=\tm{B_j}(1+T_y/\beta)^r .
\end{equation}
In particular, \(T\) parametrizes the points of \(S_m=0\) in
the residue class of \((x,y)\). For each \(T\in\pp\), take
\(T_y=-P-T\) and \(j=1\) in \eqn{eq:series} to recover the
unique pair in this class with the prescribed value of \(T\).

Regard \(T\) for the moment as a formal variable.
Substituting \(T_y=-P-T\) makes sense in \(\mathcal R[[T]]\),
since the coefficient of \(T^i\) in \((-P-T)^\ell\) is divisible
by \(P^{\ell-i}\) for \(\ell\ge i\) and \(P\in3\mathcal R\).
Reducing the coefficients modulo \(3\mathcal R\) and writing
\(t\) for the variable after reduction, we obtain
\begin{equation}\label{eq:f}
 u_j=A_j(1+t/A)^r,\qquad
 w_j=B_j(1-t/B)^r,\qquad f_j=1+u_j+w_j
 \quad\text{in }\kk[[t]].
\end{equation}
Here the powers use reduced binomial coefficients. We write
\(O(t^i)\) for an element of \(t^i\kk[[t]]\).

If \(v(S_j)<1\), the first nonzero term of \(f_j\) determines
\(v(S_j)\). We now compute the degree of this term.

\begin{lemma}\label{lem:h}
Let \(j\ne m\), \(3\nmid j\), and \(1+A_j+B_j=0\). For \(i\ge0\) put
\(\epsilon_i=1\) if \(A^{3^i}=A\), and \(\epsilon_i=0\) otherwise.
Then \(h(j)=\inord f_j\) is given by
\begin{equation}\label{eq:h}
 h(j)=
 \begin{cases}
   1 & \text{if }\pair j\ne\pair m,\\
   3^s+\epsilon_s,\quad s=\vthree(j-m) & \text{if }\pair j=\pair m .
 \end{cases}
\end{equation}
In particular, \(h(j)=2\) exactly when the pairs agree and
\(j/m\equiv-1\pmod3\). In this case the leading coefficient is \(-1/D\).
\end{lemma}

\begin{proof}
The linear coefficient is \(r(A_j/A-B_j/B)\). Since \(r\) is a
unit, this vanishes precisely when the pairs are proportional.
Both coordinate sums are \(-1\), so proportional pairs are equal.
Assume henceforth that \(\pair j=\pair m\).
If \(s=0\), then \(r\equiv-1\pmod3\), and the quadratic coefficient
is \(\binom r2(A^{-1}+B^{-1})=-1/D\).
For \(s>0\) write \(q=3^s\) and \(r=1+q b\) with \(b\in\Z_3^\times\).
In characteristic \(3\), \((1+z)^r=(1+z)(1+z^q)^b\).
Consequently
\begin{equation}\label{eq:first}
 f_j=\res b\,t^q\left(\frac{A^q-A}{D^q}-\frac{t}{D^q}\right)
       +O(t^{2q}).
\end{equation}
Here \(A^{1-q}-B^{1-q}=(AB^q-BA^q)/D^q=(A^q-A)/D^q\)
and \(A^{-q}+B^{-q}=-1/D^q\).
The coefficient of \(t^q\) vanishes precisely when \(A^q=A\).
In that case the coefficient of \(t^{q+1}\) is nonzero, since
\(q+1<2q\). This proves \eqn{eq:h}.
\end{proof}

\subsection*{Recovering coefficients from valuations}
For a positive integer \(H\) with \(v(T)=1/H\), substitution gives an
injection
\begin{equation}\label{eq:inject}
 \kk[t]/(t^H)\ \longrightarrow\ \OO/3\OO,\qquad t\longmapsto T\bmod 3\OO .
\end{equation}
Indeed, \(T^H\in3\OO\), so the map is well defined.
Lift the coefficients of a nonzero polynomial of degree less
than \(H\) to \(\mathcal R\), taking zero coefficients to zero.
The nonzero terms have distinct valuations \(j/H<1\).
The term of least degree therefore survives modulo \(3\OO\).
We can thus recover the coefficients from the value at \(T\).

\begin{proposition}\label{prop:Z}
Let \(x,y\) be units with \(S_m=0\) and \(3\nmid m\).
Suppose also that \(v(S_{Qd})>1\), where \(Q=3^k>1\) and \(3\nmid d\).
Then \(1+A_d+B_d=0\), \(d\ne m\), and
\begin{equation}\label{eq:dist}
 v(S_d)=1/Q,\qquad v(T)=1/H,\qquad H=Q h(d).
\end{equation}
Write
\[
 g_d=u_d w_d-f_d(u_d+w_d+u_d w_d).
\]
Define the unit
\begin{equation}\label{eq:Z}
 Z_{Q,d}(t)=-\frac{g_d(t)^{Q/3}}{(f_d(t)/t^{h(d)})^Q}
                  \quad\text{in }\kk[[t]] .
\end{equation}
Let \(L\in\mathcal R[[T]]\) lift \(f_d/t^{h(d)}\), and let
\(\widetilde Z\in\mathcal R[[T]]\) lift \(Z_{Q,d}\).
Then
\begin{equation}\label{eq:error}
 \frac{S_{Qd}}3\equiv L(T)^Q
 \left(\frac{T^H}3-\widetilde Z(T)\right)\pmod{3\OO}.
\end{equation}
In particular, if \(S_{Qd}=0\), then \(Z_{Q,d}\bmod t^H\)
represents \(T^H/3\) under \eqn{eq:inject}.
\end{proposition}

\begin{proof}
Reduction modulo \(\pp\) gives \((1+A_d+B_d)^Q=0\).
For \(j\ge1\), put \(G_j=x^jy^j-S_j(x^j+y^j+x^jy^j)\).
The identity \eqn{eq:cube} gives \(S_{3j}=S_j^3+3G_j\).
Taking \(j=Qd/3\), we obtain
\begin{equation}\label{eq:mod9}
 S_{Qd}\equiv S_d^Q+3G_d^{Q/3}\pmod{9\OO}.
\end{equation}
We have \(S_{Qd/3}\equiv S_d^{Q/3}\pmod{3\OO}\) by Frobenius,
and cubing improves a congruence modulo \(3\) to one modulo \(9\).
Similarly \(G_{Qd/3}\equiv G_d^{Q/3}\pmod{3\OO}\).
The congruence \eqn{eq:mod9} holds whether or not \(S_{Qd}\)
vanishes. Here \(G_d\) reduces to \(A_dB_d\ne0\).
Since \(v(S_{Qd})>1\) and \(v(3G_d^{Q/3})=1\), the ultrametric
inequality in \eqn{eq:mod9} forces \(Qv(S_d)=1\). In particular
\(d\ne m\) because \(S_m=0\).

Put \(h=h(d)\). For any lift \(L\) as above, Lemma~\ref{lem:h}
and \eqn{eq:series} give
\[
 S_d=T^h L(T)+3M(T),\qquad
 L,M\in \mathcal R[[T]],\qquad L\bmod 3=f_d(t)/t^h.
\]
Since \(L(T)\) is a unit and \(v(S_d)<1\), we have
\(h\,v(T)=1/Q\). Cubing improves the congruence modulo \(3\)
to one modulo \(9\), so \(S_d^Q\equiv T^HL(T)^Q\pmod{9\OO}\).
Substitute in \eqn{eq:mod9} and divide by \(3\) to obtain
\[
 \frac{S_{Qd}}3\equiv (T^H/3)L(T)^Q+G_d^{Q/3}\pmod{3\OO}.
\]
Under \eqn{eq:inject}, \(L(T)\) and \(G_d\) are represented by
\(f_d/t^h\) and \(g_d\), respectively. The definition of \(Z_{Q,d}\) now gives
\eqn{eq:error}.
\end{proof}

\begin{remark}\label{rem:reverse}
For the constructions below, we also need the converse calculation.
Suppose \(S_m=0\), \(d\ne m\), \(1+A_d+B_d=0\) and
\(v(T)=1/(Qh(d))\), with the same conditions on \(m,Q,d\).
Then \eqn{eq:error} holds without any assumption on \(v(S_{Qd})\).
Indeed, once \(v(T)\) is given, the last paragraph of the proof
uses only \eqn{eq:mod9} and the expansion of \(S_d\).
\end{remark}

\section{Two degrees prime to three}\label{sec:two}
We keep \(S_m=0\) and \(3\nmid m\). A second degree \(e\)
prime to \(3\) restricts \(1/v(T)\) in a different way.
The restriction already holds if \(v(S_e)\) is sufficiently large. With \(\epsilon_i\) as in
Lemma~\ref{lem:h}, put
\[
 b_i=3^i+\epsilon_i,\qquad
 \Delta_i=b_{i+1}-b_i=2\cdot 3^i+\epsilon_{i+1}-\epsilon_i.
\]
Since \(\epsilon_0=1\), we have \(b_0=2\) and
\(\Delta_0\in\{1,2\}\). The differences increase strictly,
as \(\Delta_{i+1}-\Delta_i\ge4\cdot3^i-2>0\).

If a sum vanishes, the least valuation must occur at least twice.
For \(0<v(T)<1/2\) we will group the terms so that only adjacent
groups can attain this minimum together.

\begin{lemma}\label{lem:break}
Let \(e\ne m\) with \(3\nmid e\) and put \(s=\vthree(e-m)\).
Suppose \(0<\lambda=v(T)<1\) and \(v(S_e)>\lambda\).
Then \(\pair e=\pair m\). If in addition \(\lambda<1/2\)
and \(v(S_e)>s+2\lambda\), there is an
\(i\) with \(0\le i<\vthree(e-m)\) such that
\begin{equation}\label{eq:break}
                 1/\lambda=\Delta_i .
\end{equation}
\end{lemma}

\begin{proof}
Since \(v(S_e)>0\), we have \(1+A_e+B_e=0\).
If the pairs differ, the constant term has valuation at least
\(1\) and the linear coefficient is a unit by Lemma~\ref{lem:h}.
The linear term has valuation \(\lambda\), while all higher terms
have valuation at least \(2\lambda\). Hence \(v(S_e)=\lambda\),
contrary to the hypothesis. Thus \(\pair e=\pair m\). Write
\[
 r=e/m=1+u,\qquad s=\vthree(u),\qquad u=3^s b,\quad b\in\Z_3^\times .
\]
By \eqn{eq:series}, the constant and linear terms combine to give
\begin{equation}\label{eq:bin}
 S_e=-uP+\sum_{j\ge2}\binom{1+u}{j}
         \bigl(\alpha^{1-j}T^j+\beta^{1-j}T_y^j\bigr).
\end{equation}
The denominator in the identity
\begin{equation}\label{eq:binbound}
 \binom{1+u}{j}=\frac{(1+u)u}{j(j-1)}\binom{u-1}{j-2}
\end{equation}
can cancel some of the factor \(3^s\) in \(u\).
Since the coefficient is integral, its valuation is at least
\(s-i\) for \(i=\min\{s,\vthree(j(j-1))\}\).
Let \(\mathcal B_i\) be the sum of the terms with \(j\ge2\)
giving this value of \(i\). We claim that for \(0<\lambda<1/2\),
\begin{equation}\label{eq:group}
             v(\mathcal B_i)=s-i+b_i\lambda\qquad (0\le i\le s).
\end{equation}

In \(\mathcal B_0\), the coefficient
\(\binom{1+u}{2}=(1+u)u/2\) has valuation \(s\).
Since \(T_y/T\) reduces to \(-1\), the factor
\(\alpha^{-1}+\beta^{-1}(T_y/T)^2\) reduces to \(-1/D\).
Thus the term \(j=2\) has valuation \(s+2\lambda\), strictly
less than that of every later term in this group.

For \(1\le i\le s\) put \(q=3^i\). Each index in \(\mathcal B_i\)
is \(0\) or \(1\) modulo \(q\), since \(\gcd(j,j-1)=1\).
The first two indices are \(q,q+1\), and all others are at least
\(2q\). We have
\begin{equation}\label{eq:two-coeff}
 3^{i-s}\binom{1+u}{q}\equiv
 3^{i-s}\binom{1+u}{q+1}\equiv b\pmod{3\Z_3}.
\end{equation}
To see this, write
\(\binom uq=(u/q)\prod_{\ell=1}^{q-1}(u/\ell-1)\).
Each \(u/\ell\) belongs to \(3\Z_3\), since
\(\vthree(\ell)<i\le s\), and \(q-1\) is even.
Now use
\(\binom{1+u}q=\binom uq+\binom u{q-1}\), where
\(\binom u{q-1}=\frac{u}{q-1}\binom{u-1}{q-2}\in3^s\Z_3\),
and \(\binom{1+u}{q+1}=\frac{1+u}{q+1}\binom uq\).

Keeping the terms at \(q,q+1\) gives
\begin{equation}\label{eq:precision}
 \frac{\mathcal B_i}{3^{s-i}T^q}
   = b\left(\alpha^{1-q}-\beta^{1-q}
              +(\alpha^{-q}+\beta^{-q})T\right)+E_i,\qquad
 v(E_i)\ge\min\{1-\lambda,q\lambda\}.
\end{equation}
Replacing \(T_y/T=-1-P/T\) by \(-1\) costs an error of valuation
at least \(1-\lambda\), and all later terms have relative valuation
at least \(q\lambda\). Both bounds exceed \(\lambda\).
The constant in parentheses reduces to \((A^q-A)/D^q\).
If \(A^q\ne A\), the parenthesis is a unit. Otherwise \(B^q=B\)
as well, so the constant vanishes by multiplicativity of the lifts.
The coefficient of \(T\) reduces to \(-1/D^q\ne0\), and the
parenthesis has valuation \(\lambda\). This proves \eqn{eq:group}.

The term \(-uP\) has valuation \(s+1>s+2\lambda=v(\mathcal B_0)\).
Since \(v(S_e)>s+2\lambda\), the minimum among the group valuations must occur
at least twice. The successive differences in \eqn{eq:group}
are \(-1+\Delta_i\lambda\) and increase strictly. Thus the
minimum occurs at two adjacent indices \(i,i+1\), where
\(-1+\Delta_i\lambda=0\). This proves \eqn{eq:break}.
\end{proof}

In Section~\ref{sec:two-mult} we will have \(v(T)=1/h\) for an
integer \(h\ge1\). Two values lie outside the range \(v(T)<1/2\).

\begin{lemma}\label{lem:edge}
Suppose \(S_m=0\) with \(m\ne e\), \(3\nmid me\) and
\(\pair m=\pair e\). Put \(s=\vthree(e-m)\).
\begin{enumerate}[label=\textup{(\roman*)}]
 \item If \(v(T)=1\), then \(v(S_e)=s+1\).
 \item If \(v(T)=1/2\) and \(s\ge1\), then
 \[
  v(S_e)=
  \begin{cases}
   s+1/2 & \text{if }A\ne1,\\
   s-1+2v(1-x^my^m) & \text{if }A=1 .
  \end{cases}
 \]
 In particular, if \(S_e=0\) in this case, then \(x^m,y^m\)
 are the two primitive cube roots of unity.
\end{enumerate}
\end{lemma}

\begin{proof}
Keep the notation of \eqn{eq:bin}. For \(v(T)=1\) also \(v(T_y)\ge1\).
Every term of index \(j\ge2\) has valuation at least
\(s+j-\vthree(j(j-1))>s+1\), since \(\vthree(j(j-1))\le j-2\).
Hence \(v(S_e)=v(uP)=s+1\).

For part (ii), \(T_y=-P-T\) and \(v(P)=1\) give
\(v(T_y)=v(T)=1/2\).
If \(A^3\ne A\), the term \(j=3\) has valuation \(s+1/2\)
by \eqn{eq:two-coeff}, since \(A^{-2}-B^{-2}\ne0\).
The term \(-uP\) has valuation \(s+1\), and all other terms
have valuation at least \(s+1\).
For \(j\ge4\) this follows from
\(j/2-\vthree(j(j-1))\ge1\). Indeed, if
\(\ell=\vthree(j(j-1))\ge2\), then \(j\ge3^\ell\ge2\ell+2\),
and the cases \(\ell\le1\) are immediate.
It follows that \(v(S_e)=s+1/2\) when \(A^3\ne A\).
Since \(A,B\ne0\) and \(A+B=-1\), the other possibility
\(A^3=A\) is equivalent to \(A=B=1\).

Put \(U=x^m\) and \(V=y^m\). Since \(U+V=-1\), the third
cyclotomic polynomial takes the same value at \(U\) and \(V\).
Write
\[
 N=U^2+U+1=V^2+V+1=1-UV,\qquad \gamma=(e/m-1)/3 .
\]
Since \(\pair e=\pair m=(1,1)\), both \(x^e\) and \(y^e\)
are principal units. By \eqn{eq:series},
\(x^e=U(U^3)^\gamma\) and \(y^e=V(V^3)^\gamma\).
Substitute \(U^3=1+N(U-1)\) and \(V^3=1+N(V-1)\)
in \(S_e-S_m\) to obtain
\[
 S_e=\sum_{j\ge1}\binom{\gamma}{j} N^j
                 \bigl(U(U-1)^j+V(V-1)^j\bigr).
\]
Since \(U(U-1)+V(V-1)=2(1-UV)=2N\), the first term is
\(2\gamma N^2\). Suppose \(N\ne0\). The identity
\(N=3+3T+T^2\) gives \(v(N)\ge1\).
Every term with \(j\ge2\) has valuation at least
\[
 v(\gamma)-\vthree(j)+j\bigl(v(N)+1/2\bigr)>v(\gamma)+2v(N).
\]
Here we used \(\binom\gamma j=(\gamma/j)\binom{\gamma-1}{j-1}\)
and \(\vthree(j)<j/2\) for \(j\ge2\).
Thus \(v(S_e)=s-1+2v(N)\) when \(N\ne0\). If \(N=0\),
the expansion gives \(S_e=0\), so the same formula holds
with value \(\infty\). In this case \(U+V=-1\) and \(UV=1\),
so the two numbers are the roots of \(z^2+z+1\).
\end{proof}

\section{Two degrees divisible by three}\label{sec:two-mult}
Suppose that Theorem~\ref{thm:local} fails, and let \(r\) be the
least of the three degree valuations. Divide the degrees by
\(3^r\) and raise the coordinates to this power, using
\(S_{3^r n}(x,y)=S_n(x^{3^r},y^{3^r})\). Now one degree \(m\)
is prime to \(3\). We treat two multiples of \(3\) here and
a single multiple in Section~\ref{sec:one-mult}.

Write the other two degrees as \(Qd,Re\), where
\(1<Q\le R\) are powers of \(3\) and \(3\nmid de\).
Apply Proposition~\ref{prop:Z} twice with the same parameter \(T\).
Both values of \(H\) equal \(1/v(T)\), so the two series represent
the same element \(T^H/3\) modulo \(3\OO\). By \eqn{eq:inject},
\begin{equation}\label{eq:twoZ}
 H=Qh(d)=Rh(e),\qquad Z_{Q,d}(t)\equiv Z_{R,e}(t)\pmod{t^H}.
\end{equation}

\subsection*{Unequal powers}
If \(Q<R\), then \(3\mid h(d)\). By Lemma~\ref{lem:h},
\(\pair d=\pair m\), \(h(d)=3^s\) for \(s\ge1\),
\(A^{3^s}\ne A\) and \(d/m\equiv1\pmod3\).
In particular \(A\ne B\), since \(A=B\) would force \(A=B=1\).
As \(f_d\) has order at least three, the linear term of \(g_d\)
comes from \(u_dw_d\), and
\[
 g_d=D+(B-A)t+O(t^2).
\]
The denominator in \eqn{eq:Z} is a unit in \(\kk[[t^Q]]\).
Thus the nonzero term of degree \(Q/3\) in \(g_d^{Q/3}\) survives
in \(Z_{Q,d}\). But \(Z_{R,e}\) contains only powers of \(t^{R/3}\).
Since \(Q/3<H\) and \(R/3\ge Q\), this contradicts \eqn{eq:twoZ}.

\subsection*{Equal powers}
For \(Q=R\), put \(X=x^Q,\ Y=y^Q\). Now \(d\ne e\)
and \(S_d(X,Y)=S_e(X,Y)=0\), so Section~\ref{sec:two} applies.
Put \(h=h(d)=h(e)\). The new parameter at degree \(d\) satisfies
\begin{equation}\label{eq:neww}
 v\bigl(X^d-\tm{A_d^Q}\bigr)=Qv(T)=1/h.
\end{equation}
By \eqn{eq:series}, \(x^d-\tm{A_d}\) has valuation \(v(T)\).
Expand \((\tm{A_d}+(x^d-\tm{A_d}))^Q\). Each interior term
has valuation strictly greater than \(1\), since it contains both
a factor of \(3\) and a positive power of \(x^d-\tm{A_d}\). The last term has
valuation \(Qv(T)=1/h\le1\), proving \eqn{eq:neww}.
The same argument applies to \(y^d,x,y\), since \(v(T_y)=v(T)<1\).
This calculation uses only the valuation of \(T\) and the unit
linear coefficients in \eqn{eq:series}.

For \(h\ge3\), the new parameter has valuation \(1/h<1/2\).
Lemma~\ref{lem:break} applied to \(X,Y\) with base degree \(d\)
gives \(h=2\cdot3^i+\delta\), where \(\delta\in\{-1,0,1\}\)
and \(i\ge1\) since the first difference is at most \(2\).
Yet Lemma~\ref{lem:h} gives \(h=3^s\) or
\(3^s+1\) for some \(s\ge1\), and
\[
     3^i+1 < 2\cdot3^i-1\le 2\cdot3^i+\delta
                    \le 2\cdot3^i+1 <3^{i+1}.
\]
This is impossible.

If \(h=2\), Lemma~\ref{lem:h} gives \(\pair d=\pair e=\pair m\)
and \(d\equiv e\equiv-m\pmod3\). The two pairs remain equal
after raising the coordinates to the \(Q\)-th power.
By Lemma~\ref{lem:edge}(ii), \(x^{Qd},y^{Qd}\) are primitive
cube roots of unity. Thus \(x,y\) are roots of unity.
Embed the field \(\Q(x,y)\) in \(\C\). Since three unit vectors
summing to zero form an equilateral triangle, \(S_m=0\) makes
\(x^m,y^m\) primitive cube roots as well. Since \(3\nmid m\), the order of \(x\) has \(3\)-adic valuation
\(1\). But \(x^{Qd}\) has order \(3\), forcing the same valuation
to be \(1+\vthree(Q)>1\).

\subsection*{The case of a simple zero}
It remains to handle \(h=1\). By \eqn{eq:neww} and
Lemma~\ref{lem:edge}(i), the residue pairs at \(d,e\) for
\(X,Y\) are distinct. We will show that the class of
\(S_m(X,Y)/3\) modulo \(3\OO\) is constant, then exhibit a
nonconstant term.

Write \(\xi=\tm{\res X}\) and \(\eta=\tm{\res Y}\).
As noted after \eqn{eq:neww}, \(v(X-\xi)=v(Y-\eta)=1\).
Thus \(X=\xi(1+3L)\) and \(Y=\eta(1+3M)\) for \(L,M\in\OO\).
Expanding \(S_j(X,Y)=0\) modulo \(9\OO\) and dividing by \(3\)
gives, for \(j=d,e\),
\begin{equation}\label{eq:linear}
 j(\xi^jL+\eta^j M)\equiv-\frac{1+\xi^j+\eta^j}{3}\pmod{3\OO}.
\end{equation}
The numerators on the right reduce to zero, so they lie in
\(3\mathcal R\).
The determinant \(de(\xi^d\eta^e-\xi^e\eta^d)\) is a unit.
Indeed, \(3\nmid de\) and the two distinct residue pairs cannot be
proportional since both coordinate sums are \(-1\).
The matrix is therefore invertible over \(\mathcal R\), and
\(L,M\) modulo \(3\OO\) lie in the copy of \(\kk\) in \eqn{eq:inject}.

At \(j=m\), the numerator \(1+\xi^m+\eta^m\) also lies in
\(3\mathcal R\), since it reduces to \((1+A+B)^Q=0\).
Hence the following congruence has constant right side.
\[
 \frac{S_m(X,Y)}3\equiv
 \frac{1+\xi^m+\eta^m}3 + m(\xi^m L+\eta^m M)\pmod{3\OO}.
\]
On the other hand, \eqn{eq:mod9} with \(m\)
in place of \(d\) and \(S_m(x,y)=0\) gives
\[
 \frac{1+X^m+Y^m}{3}\equiv (x^m y^m)^{Q/3}\pmod{3\OO}.
\]
Under \eqn{eq:inject} with \(H=Q\), the product \(x^my^m\)
corresponds to \((A+t)(B-t)\).
In \(\kk[t]/(t^Q)\) the right side is
\(\bigl(D+(B-A)t-t^2\bigr)^{Q/3}\).
Its term \(-t^{2Q/3}\) survives because \(2Q/3<Q\), contradicting
constancy. The corresponding term in \(T\) has valuation \(2/3\).
This is the precision we will need in Section~\ref{sec:sharp}.

\section{One degree divisible by three}\label{sec:one-mult}
It remains to consider the degrees \(m,e,Qd\), where
\(3\nmid med\) and \(Q=3^k>1\).
We now have two expressions for \(1/v(T)\).
Proposition~\ref{prop:Z} gives \(Qh(d)\ge3\), so
\(v(T)<1/2\) and Lemma~\ref{lem:break} applies. Equating
the two expressions gives
\begin{equation}\label{eq:tie}
 Qh(d)=2\cdot3^i+\epsilon_{i+1}-\epsilon_i,\qquad
 0\le i<s=\vthree(e-m),\qquad \pair e=\pair m .
\end{equation}
Since \(\Delta_0\le2\), we have \(i\ge1\). Reducing
\eqn{eq:tie} modulo \(3\) gives \(\epsilon_i=\epsilon_{i+1}\),
so \(3^kh(d)=2\cdot3^i\) and \(i\ge k\).
If \(i>k\), then \(3\mid h(d)\), and \eqn{eq:h} forces
\(h(d)\) to be a power of \(3\). This contradicts
\(h(d)=2\cdot3^{i-k}\). Hence \(i=k\) and \(h(d)=2\), so
\begin{equation}\label{eq:exception}
  i=k,\qquad s\ge k+1,\qquad H=2Q,\qquad
  \pair d=\pair m,\qquad d/m\equiv-1\pmod3 .
\end{equation}

\subsection*{The comparison through degree two}
The two groups of least valuation have indices \(k,k+1\).
The ratio of their normalizing factors will bring back the unit
\(T^{2Q}/3\) from Proposition~\ref{prop:Z}. Put \(W=A^Q-A\),
\(W'=A^{3Q}-A\) and \(Z=Z_{Q,d}\). We show that \(S_e=0\) forces
\begin{equation}\label{eq:compare}
          Z(W'-t)+D^{2Q}(W-t)=0\qquad\text{in }\kk[t]/(t^3).
\end{equation}
When \(Q=3\), the quadratic coefficient can be essential,
as Remark~\ref{rem:quadratic} shows.
Use \eqn{eq:bin} with \(u=3^sb\) and divide by \(3^{s-k}T^Q\),
whose valuation is \(s-k+1/2\). To compare the coefficients
of \(1,t,t^2\), we may discard terms of relative valuation
at least \(3v(T)=3/(2Q)\le1/2\). Only groups \(k,k+1\) remain.

The term \(-uP\) has valuation \(s+1\). For \(i<k\),
\eqn{eq:group} gives valuation at least \(s-k+1\), and for
\(i=k+j\) with \(j\ge2\) it gives at least
\(s-k-j+3^j/2\ge s-k+5/2\). Each of these exceeds the
normalizing valuation by at least \(1/2\).
For the surviving groups, the errors in \eqn{eq:precision}
have valuation at least \(1/2\), since \(q\ge Q\) and
\(\lambda=1/(2Q)\).
The second group contributes the extra factor
\[
 \frac{3^{s-k-1}T^{3Q}}{3^{s-k}T^Q}=\frac{T^{2Q}}{3},
\]
represented by \(Z\) since \(H=2Q\).
Reducing coefficients in \(\mathcal R\) introduces errors of
valuation at least \(1\). After cancelling the common unit
\(\res b\), we obtain
\[
       (W-t)/D^Q + Z(W'-t)/D^{3Q}\equiv0\pmod{t^3}.
\]
A nonzero coefficient of least degree \(j\le2\) would give
valuation \(jv(T)<3v(T)\). This proves \eqn{eq:compare}.

\subsection*{The contradiction}
By \eqn{eq:exception}, the expansions in \eqn{eq:f} are
\[
 u_d=A-t+t^2/A+O(t^3),\qquad
 w_d=B+t+t^2/B+O(t^3).
\]
Thus \(f_d=-t^2/D+O(t^3)\). The quadratic coefficient of
\(u_dw_d\) is \(A/B+B/A-1=((A+B)^2-3AB)/D=1/D\).
Since \(u_d+w_d+u_dw_d\) has constant term \(D-1\), we obtain
\[
 g_d=D+(A-B)t+t^2+O(t^3).
\]
In \eqn{eq:Z}, the denominator \((f_d/t^2)^Q\) is congruent to
\(-1/D^Q\) modulo \(t^3\) because \(Q\ge3\) is a power of \(3\).
Hence
\[
 Z\equiv D^Q\bigl(D+(A-B)t+t^2\bigr)^{Q/3}\pmod{t^3}.
\]
If \(Q\ge9\), then \(Q/3\ge3\), so \(Z\) is constant
modulo \(t^3\). The linear coefficient in \eqn{eq:compare}
gives \(Z=-D^{2Q}\) modulo \(t^3\). Substituting into the
constant term gives \(W=W'\). Thus \(A^Q=(A^3)^Q\).
Frobenius is injective, so \(A^3=A\) and \(A=B=1\).

If \(Q=3\), the quadratic coefficient on the left of \eqn{eq:compare}
is
\[
 D^3\bigl(W'-(A-B)\bigr)
 =D^3\bigl(A^9-A-(2A+1)\bigr)=D^3(A-1)^9.
\]
Its vanishing again forces \(A=B=1\).

In either case \(W=W'=0\), \(D=1\) and \(Z(0)=1\).
The linear coefficient in \eqn{eq:compare} is then \(-2\ne0\).
This proves Theorem~\ref{thm:local} and hence
Theorem~\ref{thm:ckw}. \hfill\(\square\)

\begin{remark}\label{rem:quadratic}
The following residue data show why \eqn{eq:compare} can
require the quadratic term.
For \((m,Qd,e)=(2,84,119)\), take \(A\) a root of
\(z^3+z^2+z+2\) over \(\F_3\) and \(B=-1-A\).
The cubic has no root in \(\F_3\). Direct reduction gives
\(A^{13}=B^{13}=1\). Thus \(\res x=A^7,\ \res y=B^7\) give the
same residue pair \((A,B)\) for \(m,d,e\), and \eqn{eq:exception}
holds with \(Q=3\) and \(s=2\). In \eqn{eq:compare} the constant
and linear coefficients are respectively
\[
  D^4(W'+D^2W),\qquad
  D^3\bigl((A-B)W'-D-D^3\bigr).
\]
Both vanish. Indeed, the cubic gives \(A^4=B\), \(A^9=1+A^2\),
\(D^2=1-A^2\) and \(D^3=A^2\), whence
\(D^2W=-W'\) and \((A-B)W'=-A=D+D^3\).
The quadratic coefficient is \(D^3(A-1)^9\ne0\), since
\(D\ne0\) and \(A\notin\F_3\).
\end{remark}

\section{A sharp bound for approximate zeros}\label{sec:sharp}
When the degree valuations are not all equal, how close can
the three sums come to zero at the same pair of units?
For a set \(I\) of three distinct positive integers, write
\(n=3^{a_n}d_n\) with \(3\nmid d_n\) for \(n\in I\), and put
\[
 s(I)=\max\bigl(\{0\}\cup
 \{\vthree(d_{n'}-d_n):n,n'\in I,\ n<n',\ a_n=a_{n'}\}\bigr).
\]
When the \(a_n\) are not all equal, at most one pair contributes.

\begin{theorem}\label{thm:sharp}
Let \(I\) be a set of three distinct positive integers whose
\(3\)-adic valuations are not all equal. For any units
\(x,y\in\overline{\Q}_3\),
\begin{equation}\label{eq:sharp}
 \min_{n\in I}v(S_n(x,y))\ \le\ \max\{5/3,1+s(I)\}.
\end{equation}
For every integer \(s\ge0\), one can choose \(I\) and units
\(x,y\) so that \(s(I)=s\) and equality holds in \eqn{eq:sharp}.
One may also require \(\gcd(I)=1\) and \(6\mid\prod_{n\in I}n\).
\end{theorem}

Sharpness here is over all triples with the specified value of
\(s(I)\). The two terms in the bound come from different calculations.
In the case \(h=1\) of Section~\ref{sec:two-mult}, we divided by
\(3\) and then detected a term of valuation \(2/3\). This accounts
for \(5/3\). When \(h=2\), the first term \(2\gamma N^2\) from
Lemma~\ref{lem:edge}(ii) can have valuation \(1+s(I)\).
We will see that both values occur.

\begin{proof}[Proof of the upper bound]
Write \(s=s(I)\) and \(M_0=\max\{5/3,1+s\}\).
Suppose \(v(S_n)>M_0\) for all \(n\in I\).
Normalize as in Section~\ref{sec:two-mult}. This leaves the
\(d_n\) and the equalities among the \(a_n\) unchanged, so it
preserves \(s\). Choose a normalized degree \(m\) prime to \(3\).
We may impose \(S_m=0\) exactly. In fact, the principal root
\(y_1/y=(1-S_m/y^m)^{1/m}\) gives \(y_1^m=-1-x^m\).
The binomial series gives \(v(y_1-y)>M_0\), and \(y_1^n-y^n\)
is a multiple of \(y_1-y\) in \(\OO\) for every \(n\ge1\).
Thus all three inequalities persist. We again write \(y\) for \(y_1\).

\casehead{The parameter.}
Let \(Qd\) be a normalized degree with \(Q=3^k>1\) and \(3\nmid d\).
Proposition~\ref{prop:Z} gives \eqn{eq:dist}. Since
\(v(S_{Qd}/3)>M_0-1\ge2/3\), for any lift \(\widetilde Z_{Q,d}\)
of \(Z_{Q,d}\) to \(\mathcal R[[T]]\) we obtain from \eqn{eq:error}
\begin{equation}\label{eq:approx}
 v\left(T^H/3-\widetilde Z_{Q,d}(T)\right)>2/3.
\end{equation}
A first discrepancy in degree \(j\le2H/3\) between two such
representations would have valuation \(j/H\le2/3\) by
\eqn{eq:inject}. Thus the comparison includes degree \(2H/3\).

\casehead{One multiple of three.}
Let \(e\) be the other degree prime to \(3\), so
\(s=\vthree(e-m)\). Since \(s+2v(T)\le s+2/3<M_0\),
Lemma~\ref{lem:break} gives \eqn{eq:tie}, and the argument of
Section~\ref{sec:one-mult} gives \eqn{eq:exception}. Since \(v(T)=1/(2Q)\),
\[
 v\bigl(S_e/(3^{s-k}T^Q)\bigr)>M_0-s+k-1/2
 \ge k+1/2>3v(T).
\]
Thus \(S_e\) contributes nothing through degree two after
normalization. We also know the required coefficients of \(Z_{Q,d}\)
since \(2/H\le1/3\). The contradiction in Section~\ref{sec:one-mult}
therefore applies.

\casehead{Two multiples of three.}
Write these degrees as \(Qd,Re\) with \(Q\le R\), as in
Section~\ref{sec:two-mult}. If \(Q<R\), the two series in \eqn{eq:twoZ} disagree in degree \(Q/3\). Since \(H=Qh(d)\), this term has
valuation \(Q/(3H)\le1/3\), within the range just established.

If \(Q=R\), then \(h(d)=h(e)=h\) by \eqn{eq:dist}.
Put \(X=x^Q,\ Y=y^Q\).
Here \(s=\vthree(e-d)\). As above, choose \(Y'\) with
\(S_d(X,Y')=0\) and \(v(Y'-Y)>M_0\).
Then \(v(S_e(X,Y'))>M_0\), and the parameter in \eqn{eq:neww}
still has valuation \(1/h\) since it depends only on \(X\).
If \(h\ge3\), then \(s+2/h<M_0\), so
Lemma~\ref{lem:break} forces \(\Delta_i=h\), already excluded
in Section~\ref{sec:two-mult}.

For \(h=1\), equal residue pairs would give
\(v(S_e(X,Y'))=s+1\le M_0\) by
Lemma~\ref{lem:edge}(i). For distinct pairs return to \(X,Y\),
so that \(S_m(X,Y)=S_{Qm}(x,y)\).
The additional terms in \eqn{eq:linear} are \(S_j(X,Y)/3\)
for \(j=d,e\). Both have valuation greater than \(2/3\). The inverse matrix has entries
in \(\mathcal R\), so the same estimate holds after inversion.
Thus \(S_m(X,Y)/3\) agrees with an element of \(\mathcal R\)
up to an error of valuation greater than \(2/3\).
But \eqn{eq:mod9} gives the term \(-t^{2Q/3}\), whose lift
has valuation exactly \(2/3\).

Finally let \(h=2\). By Lemma~\ref{lem:h},
\(d\equiv e\equiv-m\pmod3\), so \(s\ge1\).
Unless the residue pair at degree \(d\) for \(X,Y'\) is
\((1,1)\), Lemma~\ref{lem:edge}(ii) gives
\(v(S_e(X,Y'))=s+1/2\le M_0\).
In the remaining case \(\pair d=\pair m\) and injectivity of
Frobenius give \(A=B=1\). Put \(U=X^d,\ V=(Y')^d\) and
\(N=1-UV\). To compute \(v(N)\), first use the unadjusted
product \(XY\). We have
\[
 (xy)^m=(1+T)(-2-T),\qquad v((xy)^m-1)=2v(T)=1/Q .
\]
Write \(z=(xy)^m-1\), so \(v(z)=1/Q\).
In \((1+z)^Q-1\), the term \(z^Q\) has valuation \(1\)
and every other term has valuation greater than \(1\).
Raising a principal unit to a power prime to \(3\) preserves
the valuation of its difference from \(1\), by the geometric
sum formula. Applying this first with \(d\) and then with
\(m\), using \((xy)^{Qd}\equiv1\pmod{\pp}\), gives
\(v(1-(XY)^d)=1\). Replacing \(Y\) by \(Y'\) leaves this
valuation unchanged. Thus \(v(N)=1\) and Lemma~\ref{lem:edge}(ii) gives
\(v(S_e(X,Y'))=s-1+2v(N)=s+1\le M_0\), a contradiction.
\end{proof}

\begin{proof}[Proof of sharpness]
Suppose first that \(s\ge1\). Choose \(d=2\) and \(e=2+3^s\).
Then \(I=\{1,6,3e\}\) has spacing \(s\), gcd \(1\) and
product divisible by \(6\). To impose \(S_1=S_6=0\), set
\(y=-1-x\) and take \(x\) to be any root of \(1+z^6+(1+z)^6\).
The leading coefficient is a unit, so every root is integral.
The reduction is \(-(z-1)^6\), so both \(x\) and \(y\) reduce
to \(1\).
Here \(m=1,\ Q=3\) and \(h(d)=2\).
Since \(S_d(x^3,y^3)=S_6(x,y)=0\), no adjustment is needed.
The product calculation above gives \(v(1-(xy)^6)=1\).
The parameter at degree \(d\) for \(x^3,y^3\) has valuation
\(1/2\) by \eqn{eq:neww}, and both residue pairs equal \((1,1)\).
Lemma~\ref{lem:edge}(ii) therefore gives
\(v(S_{3e})=s-1+2=s+1\), as required.

For \(s=0\), take \(I=\{3,8,33\}\). Its gcd is \(1\), its product is divisible
by \(6\), and \(s(I)=\vthree(11-1)=0\).
We impose \(S_8=0\) and choose the parameter so that the constant
and linear terms of \(S_{3j}/3\) cancel for \(j=1,11\).

Work over a finite extension with residue field containing \(\F_9\),
enlarging it as needed. Choose \(\iota\in\F_9\) with \(\iota^2=-1\)
and put \(C=1+\iota\). Then \(C^3=1-\iota\) and \(C^4=-1\).
Take a root \(T\) of \(T^3=3(\tm\iota-T)\). It has positive
valuation, since \(v(T)\le0\) would imply \(3v(T)\ge1+v(T)\).
Thus \(\tm\iota-T\) is a unit and \(v(T)=1/3\). Set
\[
 x=\tm C(1+T)^{1/8},\qquad
 y=\tm{C^3}(1-3-T)^{1/8}.
\]
Since \(C^8=1\), we have \(x^8=1+T\) and \(y^8=1-3-T\).
Thus \(S_8=0\), and with \(m=8\) we have \(A=B=1\) and
\(T=x^8-1\), as in \eqn{eq:T}.
For \(j=1,11\) the pairs are \((C,C^3)\) and \((C^3,C)\),
respectively. Since \(1/8\equiv-1\) and \(11/8\equiv1\pmod3\),
the expansions of \(f_j\) and \(u_jw_j\) modulo \(t^3\) are
\[
 \begin{array}{c|cc}
 j & f_j & u_jw_j\\ \hline
 1  & \iota t-t^2 & -1-t^2\\
 11 & \iota t     & -1+t^2
 \end{array}
\]
by \eqn{eq:f}. Substituting in \(g_j=u_jw_j-f_j(f_j-1+u_jw_j)\)
gives, modulo \(t^3\),
\[
 g_1\equiv-1-\iota t+t^2,\qquad g_{11}\equiv-1-\iota t-t^2 .
\]
In both cases \(h(j)=1\) and \(Q=H=3\). By
Remark~\ref{rem:reverse}, the class of \(S_{3j}/3\) under
\eqn{eq:inject} is represented by
\[
 (\iota-t)(f_j/t)^3+g_j
 \equiv 1+\iota t+g_j
 \equiv\begin{cases}
 t^2 & (j=1),\\
 -t^2 & (j=11)
 \end{cases}
 \pmod{t^3},
\]
since \(T^3/3=\tm\iota-T\) and \((f_j/t)^3\equiv\iota^3\pmod{t^3}\).
Thus \(v(S_3)=v(S_{33})=1+2/3=5/3\).
\end{proof}

\section{The optimum for distinct degree valuations}\label{sec:profile}
For a nonempty finite set \(I\) of positive integers put
\[
 B(I)=\sup_{v(x)=v(y)=0}\min_{n\in I}v(S_n(x,y)),
 \qquad x,y\in\overline{\Q}_3.
\]
The pair \(x=y=1\) gives \(B(I)\ge1\). Multiplying all degrees by
the same positive integer leaves \(B(I)\) unchanged, since every
unit has a unit root of that degree. Thus any triple with pairwise
distinct degree valuations can be normalized and ordered as
\begin{equation}\label{eq:distinct}
 I=\{m,Qd,qQe\},\qquad Q=3^k,\quad q=3^r,\quad
 k,r\ge1,\quad 3\nmid mde.
\end{equation}
The order here is by valuation, irrespective of the sizes of the
degrees.

We describe a finite set \(\mathcal P\) of residue pairs. If \(d=m\)
or \(e=m\), set \(\mathcal P=\varnothing\). Otherwise start with
all \((\xi,\eta)\in(\overline{\F}_3^\times)^2\) satisfying
\[
 1+\xi^j+\eta^j=0\qquad(j=m,d,e).
\]
There are only finitely many such pairs. Apply \eqn{eq:elim} to
the smaller and larger of \(m,d\). The coefficient at the smaller
degree is the larger degree, which is nonzero in characteristic \(3\).
For each pair use \(\pair j=(\xi^j,\eta^j)\) in Section~\ref{sec:ram}.
Retain the pair in \(\mathcal P\) precisely when
\begin{equation}\label{eq:retain}
 h(d)=q h(e),\qquad Z_{Q,d}(0)=Z_{qQ,e}(0).
\end{equation}
Only the leading coefficients of \(f_d,f_e\) enter this test.
For example, if \(\ell_d\) is the coefficient of \(t^{h(d)}\)
in \(f_d\), then \(Z_{Q,d}(0)=-(A_dB_d)^{Q/3}/\ell_d^Q\).

\begin{theorem}\label{thm:profile}
For the triple \eqn{eq:distinct}, the supremum \(B(I)\) is attained, and
\begin{equation}\label{eq:profile}
 B(I)=
 \max\left(\{1\}\cup\left\{1+\frac{1}{3h(d)}:
            (\xi,\eta)\in\mathcal P\right\}\right)
 \ \le\ 1+\frac{1}{3q}.
\end{equation}
For every \(k,r\ge1\), equality in the upper bound occurs for a
triple with gcd \(1\) and product divisible by \(6\).
\end{theorem}

\begin{proof}
Suppose all three sums have valuation greater than \(b\ge1\).
As in the proof of Theorem~\ref{thm:sharp}, we can impose \(S_m=0\)
without changing the residue pair or losing any of the inequalities.
By Proposition~\ref{prop:Z} both \(d\) and \(e\) differ from \(m\),
the residue equations hold, and \(H=Qh(d)=qQh(e)\).
Reducing \eqn{eq:error} modulo \(\pp\) shows that the two constants
in \eqn{eq:retain} are both the residue of \(T^H/3\). Thus the
residue pair belongs to \(\mathcal P\).

For any retained pair, \(3\mid h(d)\). The unequal powers
calculation in Section~\ref{sec:two-mult} gives
\[
 \inord\bigl(Z_{Q,d}-Z_{Q,d}(0)\bigr)=Q/3,\qquad
 \inord\bigl(Z_{qQ,e}-Z_{qQ,e}(0)\bigr)\ge qQ/3 .
\]
In particular the two series first differ in degree \(Q/3\).
Evaluated at \(T\), their lifts differ by an element of valuation
\(Q/(3H)=1/(3h(d))\). If \(b=1+1/(3h(d))\), then
\eqn{eq:error} would make the difference have valuation strictly
greater than \(b-1\), since \(b-1<1\). This proves the required
upper bound at the given residue pair.

Conversely, fix a pair in \(\mathcal P\), and write \(z_0\ne0\)
for the common constant in \eqn{eq:retain}. In a finite extension
containing the lifts and a suitable root choose
\[
 T^H=3\tm{z_0}.
\]
Use \eqn{eq:series} with \(j=1\) to obtain the pair of units
with residues \((\xi,\eta)\), parameter \(T\) and \(S_m=0\).
Now \(v(T)=1/H\), so Remark~\ref{rem:reverse} applies to both
remaining degrees. In \eqn{eq:error} the factor \(L(T)^Q\) is a
unit and \(T^H/3=\tm{z_0}\). The two orders just computed give
\[
 v(S_{Qd})=1+\frac{Q}{3H},\qquad
 v(S_{qQe})\ge1+\frac{qQ}{3H}>v(S_{Qd}).
\]
This proves the formula, including attainment. If \(\mathcal P\)
is empty, \(x=y=1\) is optimal. Otherwise \(h(d)=q h(e)\ge q\)
at every retained pair, proving the inequality in \eqn{eq:profile}.

\casehead{Equality for every pair of gaps.}
Set
\[
 L=3q-1,\qquad m=1,\qquad d=1+qL,\qquad e=L .
\]
The degrees are distinct since \(d-qe=1\). Their gcd is \(1\),
and \(e\) is even. Choose \(a\in\F_{3q}\setminus\F_3\) and take
\[
 \xi=A=1+a,\qquad \eta=B=1-a,\qquad D=1-a^2.
\]
Both coordinates are nonzero and \(A+B=-1\). Since \(a^{3q}=a\),
the equality \(a^q=a\) would imply \(a^3=a\). Thus \(A^q\ne A\).
Since \(A,B\in\F_{3q}^{\times}\), we have \(A^L=B^L=1\).
Hence \(\pair d=(A,B)\) and \(\pair e=(1,1)\).
Lemma~\ref{lem:h} gives \(h(d)=q\) and \(h(e)=1\).
By \eqn{eq:first} and the linear coefficient in \eqn{eq:f},
the leading coefficients are
\[
 \ell_d=\res L\,\frac{a^q-a}{D^q},\qquad
 \ell_e=\res L\,\frac{B-A}{D}=\res L\,\frac{a}{D}.
\]
Since \((a^q-a)^3=a-a^3=aD\), we have
\(\ell_d^3=D\ell_e^{3q}\). Raising to the power \(Q/3\) gives
\[
 Z_{Q,d}(0)=-\frac{D^{Q/3}}{\ell_d^Q}
           =-\frac{1}{\ell_e^{qQ}}=Z_{qQ,e}(0).
\]
This pair therefore belongs to \(\mathcal P\) and attains the
bound \(1+1/(3q)\).
\end{proof}

For example, the smallest gaps \(k=r=1\) give
\(B(\{1,72,75\})=10/9\). The triple \(\{3,8,33\}\) in
Section~\ref{sec:sharp} has the same spacing \(s=0\) but gives
\(5/3\). This explains why the distinction between equal and
distinct valuations matters for a fixed triple.

There is a third possibility at spacing zero. If the normalized
degree valuations are \(0,0,k\) with \(k>0\) and \(s(I)=0\), then
\(B(I)=1\). Indeed, if all three valuations of the sums exceeded
\(1\), we could impose \(S_m=0\) at one of the two degrees prime
to \(3\). Proposition~\ref{prop:Z} would give \(0<v(T)\le1/3\).
At the other such degree \(e\), Lemma~\ref{lem:break} would
then give \(0\le i<\vthree(e-m)=0\), a contradiction.

\begin{question}\label{q:repeated}
When exactly two degree valuations agree, can one determine
\(B(I)\) by a finite test on the residue pairs and the first few
coefficients of the corresponding series? In particular, what is the
sharp bound for fixed \(s(I)\ge1\) and \(k\ge1\) when the normalized
degree valuations are \(0,0,k\)? The examples in
Section~\ref{sec:sharp} have valuations \(0,1,1\).
\end{question}

\section{Further restrictions on common projective zeros}\label{sec:odd}
\subsection*{Odd degrees}
When all three degrees are odd, the permutations of \([1:-1:0]\)
give three common projective zeros. If \(3\) divides the product
of the degrees and their gcd is \(1\), Conjecture~12 of
Mel\'anov\'a, Sturmfels and Winter~\cite{MSW} predicts that these
are all the zeros. We can narrow the possible exceptions.

\begin{theorem}\label{thm:odd}
Let \(m<n<p\) be positive odd integers with \(\gcd(m,n,p)=1\)
and \(3\mid mnp\). If the three power sums have a common projective
zero with all coordinates nonzero, then
\begin{equation}\label{eq:odd}
 (\vthree(m),\vthree(n),\vthree(p))=(0,k,k+r)
 \qquad\text{for some }k,r\ge1\text{ with }3\mid r.
\end{equation}
If \eqn{eq:odd} fails, the common projective
zeros are exactly the three permutations of \([1:-1:0]\).
\end{theorem}

\begin{proof}
A common zero with a zero coordinate can be written as
\([1:-u:0]\) after a permutation. Then \(u^j=1\) for
\(j=m,n,p\), so \(u=1\) by the gcd condition.

Suppose all coordinates are nonzero. Embed the field of coordinate
ratios in \(\overline{\Q}_3\) and normalize as in Section~\ref{sec:intro}.
The degree valuations are not all equal, so Theorem~\ref{thm:local}
excludes three unit coordinates. At least two coordinates must
be units by reduction modulo \(\pp\). Thus the point has the form
\([x:-u:1]\) with \(v(x)=\tau>0\) and \(v(u)=0\). Oddness gives
\[
 u^j=1+x^j\qquad(j=m,n,p).
\]
Reduction and the gcd condition give \(\res u=1\).

Put \(w_i=v(u^{3^i}-1)\) for \(0\le i\le\max_{j=m,n,p}\vthree(j)\).
These values are finite, since otherwise \(u^j=1\) for a degree
of largest valuation. The geometric sum for the part of \(j\)
prime to \(3\) gives
\begin{equation}\label{eq:orbit}
 j\tau=w_{\vthree(j)}\qquad(j=m,n,p).
\end{equation}
By expanding \((1+z)^3-1=3z+3z^2+z^3\), we obtain
\[
 w_{i+1}=
 \begin{cases}
  3w_i & (w_i<1/2),\\
  1+w_i & (w_i>1/2),
 \end{cases}
 \qquad
 w_{i+1}\ge3/2\quad(w_i=1/2).
\]
In particular the \(w_i\) increase strictly. By \eqn{eq:orbit}
the three degree valuations must increase in the order \(m,n,p\).
Their minimum is zero by the gcd hypothesis. Write them as
\(0,k,k+r\) with \(k,r\ge1\).

We claim that \(w_i\ge1/2\) for some \(i<k\). Otherwise
\(w_k=3^kw_0\), so \(n=3^km\). Put \(z=x^m\). We would have
\[
 (1+z)^{3^k}=1+z^{3^k}.
\]
For \(0<j<3^k\) one has
\(\vthree\binom{3^k}{j}=k-\vthree(j)\). Indeed,
\(\binom{3^k-1}{j-1}=\prod_{\ell=1}^{j-1}(3^k/\ell-1)\)
is a unit. Thus the term at \(j=3^{k-1}\) has valuation
\(1+3^{k-1}m\tau=1+w_{k-1}<3/2\). The only other interior
coefficient of valuation one occurs at \(j=2\cdot3^{k-1}\),
whose term has strictly larger valuation. All remaining interior
coefficients have valuation at least two. The unique least term
cannot cancel, proving the claim.

Take the first \(i<k\) with \(w_i\ge1/2\). We have
\(w_i=3^i m\tau\) and \(w_k>1/2\), so
\[
 (p-n)\tau=w_{k+r}-w_k=r.
\]
Thus \(\tau=r/(p-n)\in\Q\). Since \(\vthree(p-n)=k\),
we have \(\vthree(r)=k+\vthree(\tau)\).
If \(w_i=1/2\), then \(\tau=1/(2\cdot3^i m)\), giving
\(\vthree(r)=k-i\). If \(w_i>1/2\), then
\((n-3^i m)\tau=k-i\). Now \(\vthree(n-3^i m)=i\), so
\(\vthree(r)=k-i+\vthree(k-i)\). In both cases
\(\vthree(r)\ge1\), so \(3\mid r\).
\end{proof}

\begin{question}\label{q:odd}
Under the hypotheses on the degrees in Theorem~\ref{thm:odd}
and the additional condition \eqn{eq:odd}, can one exclude simultaneous solutions of
\(u^j=1+x^j\) for \(j=m,n,p\) with \(v(x)>0\), \(x\ne0\)
and \(\res u=1\)? Already when \(k=1\) and \(r=3\), the last
step of the proof leaves just the two relations \(p=n+6m\)
and \(p=4n-3m\).
\end{question}

\subsection*{Degrees prime to three}
If \(3\nmid abc\), Theorem~\ref{thm:local} places no restriction
on a common zero. Nevertheless, Section~\ref{sec:two} separates
the cyclotomic solutions from any other ones by reduction alone.

\begin{proposition}\label{prop:distinct}
Let \(a<b<c\) be positive integers with \(\gcd(a,b,c)=1\)
and \(3\nmid abc\). Suppose \(S_a=S_b=S_c=0\) at units \(x,y\).
If two of the pairs \(\pair a,\pair b,\pair c\) agree, then
\(x,y\) are the two primitive cube roots of unity.
\end{proposition}

\begin{proof}
Write \(\lambda=v(x-\tm{\res x})\). For every degree \(j\) in
the triple we have \(v(x^j-\tm{A_j})=\lambda\) by the geometric
sum formula. The analogous assertion holds for \(y\).
At least one of these two valuations is at most \(1\) by
\eqn{eq:T} and \(v(P)=1\). Interchange \(x,y\) so that
\(\lambda\) is the smaller one. If \(\lambda=1\), applying
Lemma~\ref{lem:edge}(i) to the coincident pair is a contradiction.
Since \(x-\tm{\res x}\in\pp\), we now have \(0<\lambda<1\).
Lemma~\ref{lem:break} therefore forces all three residue pairs to agree.

It suffices to prove that \(x,y\) are roots of unity. Indeed,
after embedding into \(\C\) as in Section~\ref{sec:two-mult},
\(x^j,y^j\) must be primitive cube roots at each of the three
degrees. The gcd condition then gives \(x^3=y^3=1\), and any
of the three equations shows that they are distinct and nontrivial.
Since \(3\nmid abc\), the three degrees occupy at most two residue
classes modulo \(3\). When \(\lambda=1/2\), applying
Lemma~\ref{lem:edge}(ii) to two congruent degrees gives the required torsion.

Suppose \(\lambda\ne1/2\). Take \(m=a\) and order the other
two degrees as \(e,d\) so that
\(s=\vthree(e-m)\le\vthree(d-m)\). Put
\[
 z=x^{e-m}-1,\qquad w=y^{e-m}-1,\qquad
 U=x^m,\quad V=y^m .
\]
Both \(z,w\) reduce to zero, and \(Uz+Vw=S_e-S_m=0\).
If \(z=0\), both coordinates are roots of unity, so suppose \(z\ne0\).

We claim that \(\gamma=v(z)=v(w)>1\).
If \(\lambda<1/2\), Lemma~\ref{lem:break} gives
\(1/\lambda=\Delta_i\) with \(1\le i<s\), since \(\Delta_0\le2\).
Consequently \(3^s\lambda\ge3^{i+1}/\Delta_i>1\).
If \(\lambda>1/2\), each term of index \(j\ge2\) in \eqn{eq:bin}
has valuation at least \(j\lambda>1\), since \(v(T_y)\ge\lambda\)
and \(\binom{1+u}{j}\in\Z_3\). If \(s=0\), the term \(-uP\)
would then be the unique term of valuation \(1\), contrary to \(S_e=0\).
Thus \(s\ge1\) and again \(3^s\lambda>1\).
In both cases \(\tm{\res x}^{e-m}=1\),
so we can expand \(z\) by raising
\((x/\tm{\res x})^{(e-m)/3^s}\) to the power \(3^s\).
The inner unit differs from \(1\) by an element of valuation
\(\lambda\), and all interior binomial coefficients for \(3^s\)
are divisible by \(3\). Hence \(\gamma\ge\min(1+\lambda,3^s\lambda)>1\).

Finally put \(\rho=(d-m)/(e-m)\in\Z_3\setminus\{0,1\}\).
Since \(\tm{\res x}^{e-m}=\tm{\res x}^{d-m}=1\) and likewise
for \(y\), the exponent laws on \(x/\tm{\res x},y/\tm{\res y}\)
give \(x^{d-m}=(1+z)^\rho\) and
\(y^{d-m}=(1+w)^\rho\). The constant and linear terms cancel, so
\[
 0=S_d-S_m=\sum_{j\ge2}\binom{\rho}{j}(Uz^j+Vw^j).
\]
As \(U+V=-1\), we have \(Uz^2+Vw^2=-(U/V)z^2\).
The quadratic term has valuation \(v(\rho(\rho-1))+2\gamma\).
By \eqn{eq:binbound}, the term at \(j\ge3\) has valuation at least
\[
 v(\rho(\rho-1))+j\gamma-\vthree(j(j-1))
 > v(\rho(\rho-1))+2\gamma ,
\]
since \(\vthree(j(j-1))\le j-2\) and \(\gamma>1\).
This contradiction completes the proof.
\end{proof}

Under the degree hypotheses of Proposition~\ref{prop:distinct},
a common projective zero with all coordinates nonzero can always
be normalized to a pair of units. For an even
degree this follows from Section~\ref{sec:intro}. If all degrees
are odd, a nonunit would give \(a\tau=b\tau=c\tau=w_0\)
by \eqn{eq:orbit}, which is impossible. Thus the following
question isolates the remaining case of the projective
classification for degrees prime to \(3\).

\begin{question}\label{q:units}
For degrees as in Proposition~\ref{prop:distinct}, can there be
a common zero at units for which \(\pair a,\pair b,\pair c\)
are pairwise distinct? Equivalently, can a common residue zero
with nonzero coordinates at which every two of the three curves meet transversely lift
to a common zero over the valuation ring of a finite extension
of \(\Q_3\)?
\end{question}

Indeed, at a residue zero with nonzero coordinates the two
Jacobian rows at degrees \(j,j'\) are independent precisely when
\(\pair j\ne\pair{j'}\). Multiplying the columns by \(\res x,\res y\)
and dividing the rows by \(j,j'\) gives the two residue pairs,
whose coordinate sums are both \(-1\).

\appendix
\section{Algebraic and local preliminaries}\label{app:facts}

\subsection*{The regularity criterion}
For the three forms in Theorem~\ref{thm:ckw}, regularity is
equivalent to the absence of a common projective zero.
For a regular sequence the
quotient has Hilbert series \((1-t^a)(1-t^b)(1-t^c)/(1-t)^3\),
a polynomial, so its homogeneous components vanish in high degrees.
At a common projective zero some coordinate is nonzero, and all
its powers would survive in the quotient.

Assume now that the three forms have no common projective zero.
By \eqn{eq:elim} and symmetry, the first two forms have finitely
many common projective zeros. Choose a linear form \(L\) whose zero set avoids the common zeros
of \(p_a,p_b\). Their restrictions to \(L=0\) are coprime binary
forms, since any nonconstant homogeneous common factor would have
a zero on the projective line. A common factor of \(p_a,p_b\)
would restrict either to zero or to such a common factor.
Thus \(p_a,p_b\) are coprime and form a regular sequence.
Multiplication by \(L\) is injective on \(M=\C[X,Y,Z]/(p_a,p_b)\).
Indeed, if \(Lf=gp_a+hp_b\), coprimality modulo \(L\) gives
\((g,h)\equiv r(p_b,-p_a)\pmod L\) for some polynomial \(r\).
Subtracting \(r(p_b,-p_a)\) from \((g,h)\) makes both coefficients
divisible by \(L\). Cancelling \(L\) gives \(f\in(p_a,p_b)\).

Thus \(M\) embeds in \(M[L^{-1}]\). Complete \(L\) to linear coordinates
\(U,V,L\), write \(F_j(U,V,L)\) for \(p_j\) in these coordinates and set
\[
 R=\C[U,V]/(F_a(U,V,1),F_b(U,V,1)).
\]
The highest homogeneous parts of the two dehomogenized forms
are the coprime restrictions to \(L=0\).
The quotient by these parts has Hilbert series
\((1-t^a)(1-t^b)/(1-t)^2\), a polynomial. Every monomial of
sufficiently high degree therefore reduces in \(R\) to terms
of lower degree, so \(R\) is finite dimensional.

Since every maximal ideal of \(R\) has residue field \(\C\)
and the three equations have no common zero, the image of \(F_c(U,V,1)\)
in \(R\) is a unit. Under the isomorphism \(M[L^{-1}]\cong R[L,L^{-1}]\)
induced by dehomogenization,
the form \(p_c\) is \(L^c\) times this unit. It follows that
multiplication by \(p_c\) is injective on \(M\). The ideal is proper
by homogeneity.

\subsection*{The coefficient ring and principal units}
Let \(K\) be a finite extension of \(\Q_3\), with notation as in
Section~\ref{sec:ram}.
We recall briefly why \(K\) is complete and \(\kk\) is finite.
In a basis over \(\Q_3\), let \(\|z\|\) be the maximum of the
coordinate absolute values and put
\[
 |z|=\bigl|\operatorname{N}_{K/\Q_3}(z)\bigr|_3^{1/[K:\Q_3]} .
\]
This multiplicative function extends \(|\cdot|_3\) and is compatible
in towers. It is bounded above and away from zero on \(\|z\|=1\)
by compactness, since the norm is a polynomial nonzero there.
The compactness of \(\Z_3\) follows by fixing successive digits
along a subsequence. Scaling gives \(c\|z\|\le |z|\le C\|z\|\)
for positive constants \(c,C\). Thus
\(\left|\sum z_i\right|\le (C/c)\max |z_i|\) for any finite sum.
Applied to the binomial expansion of \((u+w)^n\), this gives
\(|u+w|^n\le (C/c)\max\{|u|,|w|\}^n\). Taking \(n\)-th roots
and letting \(n\) tend to infinity gives the ultrametric inequality.
It follows that \(v=-\log_3|\cdot|\) is a valuation. The comparison
of norms gives completeness of \(K\) and compactness of its unit
ball \(\OO\), so the discrete quotient \(\kk=\OO/\pp\) is finite.

We need a complete subring \(\mathcal R\subseteq\OO\) with
residue field \(\kk\) and maximal ideal \(3\mathcal R\).
This ensures that coefficients in \(\mathcal R\) that reduce to
zero have valuation at least \(1\).
Lift the minimal polynomial of a generator of \(\kk/\F_3\) to a
monic polynomial over \(\Z_3\). The simple root lifts to a root
\(\eta\in\OO\) by Newton iteration, since the derivative is a
unit and each step at least doubles the valuation of the error.
Take \(\mathcal R=\Z_3[\eta]\) and put \(f=[\kk:\F_3]\).
For a nonzero sum \(\sum_{i=0}^{f-1}c_i\eta^i\), let
\(r=\min_i\vthree(c_i)\). After division by \(3^r\), the sum
has nonzero reduction by linear independence of
\(1,\res\eta,\ldots,\res\eta^{f-1}\) over \(\F_3\). Its original valuation is therefore \(r\).
Completeness follows by taking limits of the coefficients.
A geometric series lifts each residue inverse to an inverse in
\(\mathcal R\).

For \(A\in\kk^\times\), let \(\tm A\) denote its Teichm\"uller
lift, the unique lift in \(\mathcal R\) satisfying
\(\tm A^{|\kk|-1}=1\). The same simple-root argument gives
existence and uniqueness. These lifts are multiplicative.

For \(z\in\pp\) and \(r\in\Z_3\), put
\[
 (1+z)^r=\sum_{j\ge0}\binom rj z^j.
\]
The series converges. Each binomial coefficient lies in \(\Z_3\) by density of the
nonnegative integers, and the \(j\)-th term for \(j\ge1\) has
valuation at least \(jv(z)\), uniformly in \(r\).
The exponent laws follow by continuity. If \(3\nmid m\), the
series with \(r=1/m\) gives the unique \(m\)-th root reducing
to \(1\). The ratio \(w\) of two such roots satisfies \(w^m=1\),
and \(1+w+\cdots+w^{m-1}\) reduces to \(m\ne0\).

\section*{Use of artificial intelligence}
OpenAI Codex contributed substantially to the mathematical arguments
and to the preparation of the manuscript. Separate Codex sessions
checked the proofs. Google Gemini provided editorial suggestions.


\begin{thebibliography}{CKW}
\bibitem[Ab]{Ab}
A.~Abedelfatah,
\emph{Two infinite families of regular sequences of power sums in three variables},
preprint (2026), \href{https://arxiv.org/abs/2609.07932}{arXiv:2609.07932}.

\bibitem[CKW]{CKW}
A.~Conca, C.~Krattenthaler and J.~Watanabe,
\emph{Regular sequences of symmetric polynomials},
Rend. Sem. Mat. Univ. Padova \textbf{121} (2009), 179--199.
\href{https://arxiv.org/abs/0801.2662}{arXiv:0801.2662}.

\bibitem[CSS]{CSS}
A.~Conca, A.~K.~Singh and K.~Soundararajan,
\emph{Ideals generated by power sums},
Rev. Roumaine Math. Pures Appl. \textbf{70} (2025), 49--71.
\href{https://doi.org/10.59277/RRMPA.2025.49.71}{doi:10.59277/RRMPA.2025.49.71}.

\bibitem[MSW]{MSW}
H.~Mel\'anov\'a, B.~Sturmfels and R.~Winter,
\emph{Recovery from power sums},
Exp. Math. \textbf{33} (2024), 225--234.
\href{https://arxiv.org/abs/2106.13981}{arXiv:2106.13981}.
\end{thebibliography}
\end{document}